\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{primitive-snarks}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{primitive-snarks}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Problem,numbered=no]{problemnn}
\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{primitive-snarks}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{primitive-snarks}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{primitive-snarks}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{primitive-snarks}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@BGHM13\endcsname{%
  Gunnar Brinkmann, Jan Goedgebeur, Jonas H\"agglund and Klas Markstr\"om.
  \href{https://doi.org/10.1016/j.jctb.2013.05.001}{\emph{Generation and properties of snarks}}.
  J.~Combin. Theory Ser.~B \textbf{103}(4) (2013), 468--488.}
\expandafter\def\csname paper@Gh08\endcsname{%
  Mohammad Ghebleh.
  \href{https://doi.org/10.37236/768}{\emph{Circular chromatic index of generalized Blanu\v{s}a snarks}}.
  Electron. J. Combin. \textbf{15} (2008), R44.}
\expandafter\def\csname paper@I75\endcsname{%
  Rufus Isaacs.
  \href{https://doi.org/10.1080/00029890.1975.11993805}{\emph{Infinite families of nontrivial trivalent graphs which are not Tait colorable}}.
  Amer. Math. Monthly \textbf{82}(3) (1975), 221--239.}
\expandafter\def\csname paper@KMN13\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a and Roman Nedela.
  \href{https://doi.org/10.1016/j.ejc.2012.07.019}{\emph{6-decomposition of snarks}}.
  European J.~Combin. \textbf{34}(1) (2013), 111--122.}
\expandafter\def\csname paper@LEC67\endcsname{%
  Abraham Lempel, Shimon Even and Israel Cederbaum.
  \emph{An algorithm for planarity testing of graphs}.
  In: Theory of Graphs (International Symposium, Rome, 1966),
  Gordon and Breach, New York (1967), 215--232.}
\expandafter\def\csname paper@NS96\endcsname{%
  Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1002/(SICI)1097-0118(199607)22:3<253::AID-JGT6>3.0.CO;2-L}{\emph{Decompositions and reductions of snarks}}.
  J.~Graph Theory \textbf{22}(3) (1996), 253--279.}
\expandafter\def\csname paper@U26\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.00727}{\emph{Graph Puzzles IV.3-preview: Unrealisable colour sets of cubic 6-poles and non-removable hexagons in snarks}}.
  Hexagon preprint 2612.00727 (2026).}

\title[Graph Puzzles IV.5-preview: Primitive snarks]{Graph Puzzles IV.5-preview: The Petersen graph is the only $2$-connected primitive snark}
\author{Nikolay Ulyanov + AI-Slop}
\date{25 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.5-preview: The Petersen graph is the only 2-connected primitive snark},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\newcommand{\Db}{\mathit{Db}}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
Karab\'a\v{s}, M\'a\v{c}ajov\'a and Nedela asked for a description of
the primitive snarks, those admitting neither a proper reduction nor a
proper decomposition. Here a snark is a cubic graph with no
$3$-edge-colouring. A decomposition cuts a snark into two colourable
parts and extends each part to a snark by attaching a colourable
complement. It is proper if both resulting snarks, called factors,
have fewer vertices than the original. Following a suggestion of
Nedela and \v{S}koviera, we require both factors of a $2$-connected
snark to be bridgeless. Under this convention the only primitive
snarks are the Petersen graph and the dumbbell graph. Every other
$2$-connected irreducible snark has a proper decomposition into simple
$2$-connected factors with at most nine vertices in each complement.
For such a snark of order at least $20$ we find a cut with a leaf
on each side and extend each side using the Petersen graph with two
adjacent vertices removed and at most one further vertex. The two
Blanu\v{s}a snarks of order $18$ are dot products of Petersen graphs.
If instead one excludes only the dumbbell graph as a factor, no
$2$-connected snark is primitive. The Petersen graph itself decomposes
properly into two loopless snarks of order six, each with a bridge.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
Karab\'a\v{s}, M\'a\v{c}ajov\'a and Nedela~\bothcite{KMN13} sought a
description of the primitive snarks. We prove that the Petersen graph
and the dumbbell graph are the only ones under the convention on
bridgeless factors explained below (\Cref{cor:primitive}). We also
give the classification under the alternative convention.

A \emph{snark} is a cubic graph with no $3$-edge-colouring. Following
Nedela and \v{S}koviera~\bothcite{NS96} we allow a snark to have
loops and multiple edges and impose no condition on its connectivity
or girth. An edge cut with $k$ edges separates a snark $G$ into two
parts, each of which keeps $k$ dangling edges. If one of the parts has
no $3$-edge-colouring, then the other part can be replaced by a part
with at most one vertex, and the result is again a snark, a
\emph{$k$-reduction} of~$G$. If both parts are $3$-edge-colourable,
then each of them can be extended to a snark by attaching a
$3$-edge-colourable graph with $k$ dangling edges, called its
\emph{complement}; the two snarks
obtained in this way are the \emph{factors} of a
\emph{$k$-decomposition} of~$G$. A reduction or a decomposition is
\emph{proper} if every snark it produces has fewer vertices than~$G$.
The precise definitions are given in \Cref{sec:preliminaries}.

A snark is \emph{irreducible} if it has no proper $k$-reduction for
any~$k$, and \emph{indecomposable} if it has no proper
$k$-decomposition for any~$k$. Nedela and \v{S}koviera characterised
the irreducible snarks. The \emph{dumbbell graph} $\Db$ consists of
two vertices joined by an edge, with a loop at each of them. A snark
other than $\Db$ is irreducible if and only if it is \emph{bicritical},
which means that the removal of any two distinct vertices leaves a
$3$-edge-colourable graph \citep[Theorem~4.4 and Corollary~4.6]{NS96}.
Such a snark is $2$-connected and simple and has girth at least five
\citep[Proposition~4.8]{NS96}. Much less is known about
decompositions. There is a function $\kappa$ such that the complements
in a $k$-decomposition can always be chosen with at most $\kappa(k)$
vertices \citep[Theorem~3.1]{NS96}. The minimum bounds for
$k=2,3,4,5$ are $0,1,2,5$, respectively \citep[p.~275]{NS96}.
Karab\'a\v{s}, M\'a\v{c}ajov\'a and Nedela investigated $\kappa(6)$
without determining its value. They call an irreducible and
indecomposable snark \emph{primitive}. We phrase their stated aim
as a problem.

\begin{problemnn}[Karab\'a\v{s}, M\'a\v{c}ajov\'a and Nedela {\citep[p.~112]{KMN13}}]
Describe the primitive snarks.
\end{problemnn}

The authors of the problem write that it seems intractable at
present, and that the Petersen graph is the only $2$-connected
primitive snark known to them. They report that no other
$2$-connected snark of order at most $32$ is both irreducible and
indecomposable
\citep[p.~113]{KMN13}.

Before the problem can be answered, the definition of a proper
decomposition has to be completed in one respect, which Nedela and
\v{S}koviera discuss at the end of their paper. Let $u$ and $w$ be two
vertices at distance two in a $2$-connected irreducible snark~$G$. The
six edges incident with $u$ or $w$ form an edge cut, and both of its
parts are $3$-edge-colourable. The part that consists of $u$ and $w$
is extended to $\Db$ by three edges, and the other part is extended,
without new vertices, to a snark that has a loop at the common
neighbour of $u$ and~$w$. So $G$ has a proper $6$-decomposition into
$\Db$ and a snark with a bridge, and, if the definition is read
literally, no $2$-connected snark is primitive. Nedela and
\v{S}koviera suggested two ways to exclude such decompositions: to
forbid decompositions of $2$-connected snarks into snarks with
bridges, or to forbid decompositions in which $\Db$ is one of the
factors \citep[p.~275]{NS96}. We adopt the first suggestion. Thus a
$2$-connected snark is \emph{primitive} if it is irreducible and has
no proper decomposition into two bridgeless snarks, and a snark that
is not $2$-connected is primitive if it is irreducible and
indecomposable.

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:main}
Let $G$ be a $2$-connected irreducible snark other than the Petersen
graph. Then $G$ has an edge cut whose two sides induce connected
subgraphs containing cycles, and a proper decomposition at this cut in
which both factors are simple $2$-connected snarks and both
complements have at most nine vertices.
\end{theorem}

\begin{corollary}\label{cor:primitive}
The Petersen graph is the only $2$-connected primitive snark, and the
dumbbell graph is the only primitive snark that is not $2$-connected.
\end{corollary}

The Petersen graph is primitive because it is irreducible and no
bridgeless snark has fewer vertices. The second suggestion of Nedela
and \v{S}koviera leads to a different outcome. Let $Q$ be the cubic graph
with vertices $a,b,c,d,e,f$ in which $abc$ and $def$ are triangles,
the edges $ab$ and $ef$ are doubled, and $cd$ is a bridge.

\begin{proposition}\label{prop:bridges}
The Petersen graph has a proper $7$-decomposition in which both
factors are isomorphic to~$Q$.
\end{proposition}

The graph $Q$ has no loops, so the decomposition of
\Cref{prop:bridges} remains available even if all factors with loops
are excluded. Together with \Cref{thm:main} this shows that, if only
decompositions with a factor $\Db$ are excluded, then no $2$-connected
snark is primitive. Under this convention, as under the literal
definition, $\Db$ alone is primitive.

The proof of \Cref{thm:main} rests on one observation. Let $F$ be the
graph with four dangling edges obtained from the Petersen graph by
removing two adjacent vertices $p$ and~$q$. In every
$3$-edge-colouring of $F$ the two dangling edges that were incident
with $q$ receive the same colour. The same holds with any simple snark
in place of the Petersen graph \citep[proof of Proposition~4.2]{NS96},
and it is the reason why the dot product of Isaacs~\bothcite{I75}
yields snarks. Suppose now that one side $X$ of an edge cut of $G$
contains a vertex $z$ with only one neighbour in~$X$.
Two edges of the cut are incident with~$z$, and every
$3$-edge-colouring of the part on $X$ gives them different colours.
Attaching these two dangling edges to the two dangling edges of $F$
at $q$ therefore produces an uncolourable graph, whatever is done with
the remaining dangling edges.

In \Cref{sec:completion} we show that the remaining dangling edges can
be joined, with the help of at most one further vertex, so that the
factor has no bridges and no parallel edges. In \Cref{sec:cut} we show
that a $2$-connected irreducible snark with at least $20$ vertices has
an edge cut such that each side induces a connected subgraph with a
cycle, a vertex of degree one and at least ten vertices. Starting
from an $st$-numbering of Lempel, Even and
Cederbaum~\bothcite[-3.0cm]{LEC67} we search for this cut by
exchanging vertices between the two sides. Both factors of the resulting decomposition
then have fewer vertices than~$G$. The $2$-connected irreducible
snarks with fewer than $20$ vertices are the Petersen graph and the
two Blanu\v{s}a snarks \citep[p.~276]{NS96}, in agreement with the
enumeration of Brinkmann, Goedgebeur, H\"agglund and
Markstr\"om~\bothcite{BGHM13} of the small snarks, and the
Blanu\v{s}a snarks are dot products of two copies of the Petersen
graph, as Ghebleh~\bothcite{Gh08} describes. The proofs of
\Cref{thm:main} and \Cref{cor:primitive} are completed in
\Cref{sec:proofs}, and \Cref{prop:bridges} is proved in
\Cref{sec:bridges}.

The factors in \Cref{thm:main} are in general not irreducible. When
$G$ has at least $20$ vertices, each factor constructed in the proof
contains a copy of the Petersen graph minus a vertex that is joined to
the rest of the factor by three edges; these form a $3$-edge-cut with
cycles on both sides, which an irreducible snark does not have
\citep[Proposition~4.8]{NS96}. The definition of a decomposition asks
of the factors only that they are snarks, and our convention adds that
they are bridgeless; factors with a triangle already occur in the
examples of \citep[p.~113]{KMN13}, where the flower snark $J_{2k+1}$
is decomposed into $J_{2k-1}$ and~$J_3$. The proof gives no bound
on the cut size independent of the order of~$G$. It therefore does
not classify the \emph{$k$-simple} snarks of Nedela and \v{S}koviera,
which have no
proper $m$-reduction and no proper $m$-decomposition for any $m<k$
and are characterised for $k\leq 6$
\citep[Theorems~5.2, 5.4 and~6.1]{NS96}. Nor does it determine the
complements needed in $6$-decompositions \citep{KMN13}. See
also~\bothcite{U26} for the colour sets of cubic $6$-poles that arise
there.

\section{Preliminaries}\label{sec:preliminaries}

\subsection{Multipoles and colourings}

\narrowmeasure
The following notions are those of \citep[Section~2]{NS96} and
\citep[Section~2]{KMN13}. A \emph{multipole} $M$
consists of a finite set of vertices and a finite set of edges. Every
edge has two ends, and each end either is incident with a vertex or is
a \emph{free end}. An edge with exactly one free end is a
\emph{dangling edge}, and an edge with two free ends is an
\emph{isolated edge}. Every vertex is incident with exactly three
ends. A multipole with $k$ free ends is a \emph{$k$-pole}; thus a
$0$-pole is a cubic graph, which may have loops and multiple edges.
Given two
$k$-poles $M$ and $N$ and a bijection between their sets of free ends,
the \emph{junction} $M*N$ is the cubic graph obtained from the
disjoint union of $M$ and $N$ by identifying each free end of $M$ with
the corresponding free end of~$N$, so that the two edges concerned
merge into one; a circle without vertices, which can arise from
isolated edges of $M$ and~$N$, is discarded. The junction depends on
the bijection, which we specify whenever it matters.

Let $G$ be a cubic graph and $X\subseteq V(G)$. We write $\delta(X)$
for the set of edges of $G$ with exactly one end in~$X$, and $G[X]$
for the subgraph induced by~$X$. The multipole $M_X$ has vertex set
$X$; its edges are the edges of $G[X]$ and one dangling edge for each
edge of $\delta(X)$, incident with the end of that edge in~$X$. Thus
$M_X$ is a $k$-pole with $k=|\delta(X)|$, and $G=M_X*M_Y$ for
$Y=V(G)\setminus X$ and the natural bijection. A \emph{leaf} of a
graph is a vertex of degree one. If $z$ is a leaf of $G[X]$, then two
dangling edges of $M_X$ are incident with~$z$.

A \emph{colouring} of a multipole assigns one of the colours $1,2,3$
to each edge in such a way that the three ends at every vertex receive
three different colours. A multipole is \emph{colourable} if it has a
colouring, and a \emph{snark} is a cubic graph that is not colourable.

\begin{lemma}[Parity Lemma {\citep[Lemma~2.2]{NS96}}]\label{lem:parity}
In a colouring of a $k$-pole, the number of free ends of each colour
is congruent to $k$ modulo~$2$.
\end{lemma}

In particular a cubic graph with a bridge is a snark, because a
$1$-pole is not colourable, and so is a cubic graph with a loop. A
graph is \emph{$2$-connected} if it is connected, has more than two
vertices and has no cut vertex. A
connected cubic graph $B$ without bridges has no cut vertex: if $v$
were a cut vertex, then, since $v$ has degree three, some component of
$B-v$ would be joined to $v$ by a single edge, which would be a
bridge.
Hence a connected bridgeless cubic graph with more than two vertices
is $2$-connected.

\subsection{Reductions and decompositions}

Let $G$ be a snark and let $G=M*N$ for two $k$-poles $M$ and~$N$.
We include $k=0$, when the junction is disjoint union
\citep[p.~262]{NS96}. If
one of them, say~$M$, is not colourable, then $M*N'$ is a snark for
every $k$-pole~$N'$. Let $N'$ consist of isolated edges, together with
one vertex incident with three dangling edges if $k$ is odd and
$k>1$, and let $N'$ be a vertex with a loop and a dangling edge if
$k=1$. The snark $M*N'$ is a \emph{$k$-reduction} of~$G$. Suppose now
that $M$ and $N$ are both colourable. A \emph{$k$-decomposition} of
$G$ is a pair of snarks $M*M'$ and $N*N'$, each with at most $|V(G)|$
vertices, where $M'$ and $N'$ are colourable $k$-poles. The two snarks
are the \emph{factors} of the decomposition, and $M'$ and $N'$ are the
\emph{complements} of $M$ and~$N$. A reduction or a decomposition is
\emph{proper} if each snark it produces has fewer vertices than~$G$.
A snark is \emph{irreducible} if it has no proper $k$-reduction for
any~$k$, and \emph{indecomposable} if it has no proper
$k$-decomposition for any~$k$. These are the definitions of
\citep[Section~2]{KMN13} for positive $k$. Nedela and \v{S}koviera
\citep[p.~262]{NS96} also allow both parts to be uncolourable. A
proper decomposition of that kind already gives a proper reduction,
since the replacement in a reduction has minimum order among
$k$-poles. All decompositions constructed in this paper
arise from a partition $\{X,Y\}$ of $V(G)$, with $M=M_X$ and
$N=M_Y$; we then speak of a decomposition \emph{at $\delta(X)$}.

A snark $G$ is \emph{bicritical} if $M_{V(G)\setminus\{u,v\}}$ is
colourable for any two distinct vertices $u$ and~$v$. A snark other
than $\Db$ is irreducible if and only if it is bicritical
\citep[Theorem~4.4(c) and Corollary~4.6]{NS96}; in particular the two
notions coincide for $2$-connected snarks.

\begin{definition}\label{def:primitive}
A decomposition of a snark $G$ is \emph{admissible} if both factors
are bridgeless or $G$ is not $2$-connected. A snark is
\emph{primitive} if it is irreducible and has no admissible proper
decomposition.
\end{definition}

\subsection{Irreducible snarks}

\begin{lemma}\label{lem:bicritical}
Let $G$ be a $2$-connected irreducible snark and let $\{X,Y\}$ be a
partition of $V(G)$.
\begin{enumerate}
\item\label{it:girth} $G$ is simple and has girth at least five.
\item\label{it:colourable} If $|Y|\geq 2$, then $M_X$ is colourable.
\item\label{it:cut} If $|X|\geq 2$ and $|Y|\geq 2$, then
  $|\delta(X)|\geq 4$.
\end{enumerate}
\end{lemma}

\begin{proof}
The snark $G$ is bicritical. In particular the removal of any two
adjacent vertices leaves a colourable multipole; snarks with this
property are called critical in~\citep{NS96}, and
statement~\ref{it:girth} is part of \citep[Proposition~4.8]{NS96}.
For~\ref{it:colourable} let $u$ and $v$ be two vertices of~$Y$. A colouring of $M_{V(G)\setminus\{u,v\}}$
induces a colouring of~$M_X$, in which each dangling edge takes the
colour of the edge of $\delta(X)$ it comes from. For~\ref{it:cut}
suppose that $k=|\delta(X)|\leq 3$. Then $k\geq 2$, because $G$ is
connected and bridgeless. By~\ref{it:colourable} both $M_X$ and $M_Y$
have colourings. By \Cref{lem:parity} each of them gives the same
colour to its two dangling edges if $k=2$, and three different colours
to its three dangling edges if $k=3$. After a permutation of the
colours of $M_Y$ the two colourings agree on $\delta(X)$ and combine
to a colouring of~$G$, a contradiction.
\end{proof}

\section{Extending a multipole that has a leaf}\label{sec:completion}

\narrowmeasure
Throughout the paper $P$ denotes the Petersen graph, $p$ and $q$ are
two adjacent vertices of~$P$, and $F=M_{V(P)\setminus\{p,q\}}$. The
$4$-pole $F$ has eight vertices. Two of its dangling edges come from
the edges of $P$ that join $p$ to its neighbours $p_1,p_2$ other
than~$q$, and two from the edges that join $q$ to its neighbours
$q_1,q_2$ other than~$p$; we call them the dangling edges of $F$
\emph{at~$p$} and \emph{at~$q$}, respectively. See
Figure~\hyperlink{gp:fig:F}{1}(a).

\begin{figure}[htbp]
\hypertarget{gp:fig:F}{}%
\centering
\begin{tikzpicture}[x=8.6mm,y=8.6mm,line cap=round,line join=round,
  vertex/.style={circle,fill=black,inner sep=1.35pt},
  gone/.style={circle,draw=black!55,fill=white,inner sep=1.35pt},
  one/.style={draw=matchone,line width=1.15pt},
  two/.style={draw=matchtwo,line width=1.15pt,dash pattern=on 4pt off 2pt},
  three/.style={draw=matchthree,line width=1.3pt,dash pattern=on 1pt off 2.2pt},
  plain/.style={draw=black,line width=.8pt},
  lab/.style={font=\footnotesize,inner sep=1.5pt}]
\begin{scope}
\foreach \i in {1,2,3,4}{
  \coordinate (u\i) at ({2*cos(180+72*\i)},{2*sin(180+72*\i)});
  \coordinate (v\i) at ({cos(180+72*\i)},{sin(180+72*\i)});}
\coordinate (p) at (-2,0);
\coordinate (q) at (-1,0);
\draw[one] (u1)--(u2);
\draw[two] (u2)--(u3);
\draw[one] (u3)--(u4);
\draw[two] (u1)--(v1);
\draw[three] (u2)--(v2);
\draw[three] (u3)--(v3);
\draw[two] (u4)--(v4);
\draw[one] (v1)--(v3);
\draw[three] (v1)--(v4);
\draw[one] (v2)--(v4);
\draw[three] (u1)--($(u1)!.56!(p)$);
\draw[three] (u4)--($(u4)!.56!(p)$);
\draw[two] (v2)--($(v2)!.62!(q)$);
\draw[two] (v3)--($(v3)!.62!(q)$);
\foreach \i in {1,2,3,4}{\node[vertex] at (u\i) {};\node[vertex] at (v\i) {};}
\node[gone] at (p) {};
\node[gone] at (q) {};
\node[lab,left] at (p) {$p$};
\node[lab,above=1.5pt] at (q) {$q$};
\node[lab,below left] at (u1) {$p_1$};
\node[lab,above left] at (u4) {$p_2$};
\node[lab] at ($(v2)+(250:.36)$) {$q_1$};
\node[lab] at ($(v3)+(110:.36)$) {$q_2$};
\node[lab] at (-.2,-2.85) {(a)};
\end{scope}
\begin{scope}[xshift=64mm]
\foreach \i in {1,2,3,4}{
  \coordinate (u\i) at ({2*cos(180+72*\i)},{2*sin(180+72*\i)});
  \coordinate (v\i) at ({cos(180+72*\i)},{sin(180+72*\i)});}
\coordinate (z) at (-1,0);
\coordinate (y) at (-3.45,0);
\coordinate (w1) at (-3.45,-1.55);
\coordinate (w2) at (-3.45,1.55);
\draw[rounded corners=4pt,fill=black!5,draw=black!50,line width=.6pt]
  (-4.75,-2.25) -- (-2.85,-2.25) -- (-2.85,-.38) -- (-.68,-.38) --
  (-.68,.38) -- (-2.85,.38) -- (-2.85,2.25) -- (-4.75,2.25) -- cycle;
\draw[plain] (u1)--(u2)--(u3)--(u4);
\draw[plain] (u1)--(v1) (u2)--(v2) (u3)--(v3) (u4)--(v4);
\draw[plain] (v1)--(v3) (v1)--(v4) (v2)--(v4);
\draw[plain] (z)--(v2) (z)--(v3);
\draw[plain] (z)--(y);
\draw[plain] (u1)--(w1);
\draw[plain] (u4)--(w2);
\foreach \i in {1,2,3,4}{\node[vertex] at (u\i) {};\node[vertex] at (v\i) {};}
\node[vertex] at (z) {};
\node[vertex] at (y) {};
\node[vertex] at (w1) {};
\node[vertex] at (w2) {};
\node[lab,above=1.5pt] at (z) {$z$};
\node[lab,left] at (y) {$y$};
\node[lab,left] at (w1) {$w_1$};
\node[lab,left] at (w2) {$w_2$};
\node[lab,below=1pt] at (u1) {$p_1$};
\node[lab,above=1pt] at (u4) {$p_2$};
\node[lab] at ($(v2)+(250:.36)$) {$q_1$};
\node[lab] at ($(v3)+(110:.36)$) {$q_2$};
\node[lab] at (-3.8,2.6) {$J-g_1-g_2$};
\node[lab] at (-1.5,-2.85) {(b)};
\end{scope}
\end{tikzpicture}
\caption{(a) The $4$-pole $F$ obtained from the Petersen graph by removing the adjacent vertices $p$ and~$q$, with a colouring: solid, dashed and dotted edges have colours $1$, $2$ and~$3$. (b) The graph $J^+$ in the proof of \Cref{prop:completion}: the leaf $z$ takes the place of~$q$, and the added edges $zw_1$ and $zw_2$ of $J$ are replaced by $w_1p_1$ and~$w_2p_2$.}\label{fig:F}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:F}{}\fi

\begin{lemma}[Nedela and \v{S}koviera {\citep[proof of Proposition~4.2]{NS96}}]\label{lem:F}
The $4$-pole $F$ is colourable, and every colouring of $F$ assigns the
same colour to the two dangling edges at~$q$.
\end{lemma}

\begin{proof}
A colouring of $F$ is shown in Figure~\hyperlink{gp:fig:F}{1}(a).
Suppose that some colouring of $F$ gives the dangling edges at $q$ two
different colours, say $1$ and~$2$. By \Cref{lem:parity} each colour
appears on an even number of the four dangling edges, so the dangling
edges at $p$ are also coloured $1$ and~$2$. Attaching the dangling
edges at $p$ to $p$ and those at $q$ to~$q$, and colouring the edge
$pq$ with~$3$, we obtain a colouring of~$P$. This is impossible,
because $P$ is a snark.
\end{proof}

\begin{proposition}\label{prop:completion}
Let $G$ be a $2$-connected irreducible snark and let $X$ be a set of
at least three vertices of $G$ such that $G[X]$ is connected and has a
leaf. Put $k=|\delta(X)|$. Then there are a colourable $k$-pole~$M'$,
with eight vertices if $k$ is even and nine vertices if $k$ is odd,
and a junction $M_X*M'$ that is a simple $2$-connected snark.
\end{proposition}

The rest of this section is the proof of \Cref{prop:completion}. Write
$H=G[X]$ and let $z$ be a leaf of~$H$. By
\Cref{lem:bicritical}\ref{it:girth} the graph $H$ is simple. For a
graph of maximum degree at most three, the \emph{deficiency} of a
vertex $v$ is $3-\deg(v)$. The deficiencies of the vertices of $H$ add
up to~$k$; the deficiency of $z$ is~$2$, and no vertex has
deficiency~$3$, because $H$ is connected and has more than one vertex.

We first show that $k\geq 5$. The set $X\setminus\{z\}$ has at
least two vertices, and so has its complement in $V(G)$, which
contains $z$ and its two neighbours outside~$X$. One edge joins
$z$ to $X\setminus\{z\}$ and two edges join $z$ to $V(G)\setminus X$,
so $|\delta(X\setminus\{z\})|=k-1$, and
\Cref{lem:bicritical}\ref{it:cut} gives $k-1\geq 4$.

Next we define a graph $H'$. If $k$ is even, let $H'=H$. If $k$ is
odd, then the vertices other than $z$ have total deficiency
$k-2\geq 3$, so two distinct vertices $x_1,x_2$ other than $z$ have
positive deficiency; let $H'$ be obtained from $H$ by adding a new
vertex $t$ adjacent to $x_1$ and~$x_2$. In both cases $H'$ is a
connected simple graph of maximum degree at most three, no vertex of
$H'$ has deficiency~$3$, the vertex $z$ is a leaf of~$H'$, and the
total deficiency $\ell$ of $H'$ is even: $\ell=k\geq 6$ if $k$ is
even, and $\ell=k-1\geq 4$ if $k$ is odd.

\pagebreak
\adaptivemeasure
\begin{lemma}\label{lem:deficient}
For every bridge $b$ of~$H'$, each component of $H'-b$ contains a
vertex of positive deficiency.
\end{lemma}

\begin{proof}
Let $b$ be a bridge of~$H$. If all vertices of a component $C$ of
$H-b$ had deficiency $0$ in~$H$, then $b$ would be the only edge of
$G$ leaving~$V(C)$, and $G$ would have a bridge. This proves the lemma
if $H'=H$. Let $H'\neq H$. The two edges at $t$ lie on a cycle of
$H'$, formed with a path of $H$ from $x_1$ to~$x_2$. So a bridge $b$
of $H'$ is a bridge of $H$ for which $x_1$ and $x_2$ lie in the same
component of~$H-b$. The component of $H'-b$ that contains this
component also contains~$t$, which has deficiency~$1$. The other
component of $H'-b$ is a component of $H-b$ whose vertices have the
same degrees in $H'$ as in~$H$, and it contains a vertex of positive
deficiency by the first part of the proof.
\end{proof}

A \emph{closure} of $H'$ is a cubic graph $J$ obtained from $H'$ by
adding $\ell/2$ new edges, none of them a loop. The new edges are the
\emph{added edges} of~$J$. Every vertex is incident with as many added
edges as its deficiency; in particular $z$ is incident with exactly
two.

\begin{lemma}\label{lem:closure}
The graph $H'$ has a bridgeless closure.
\end{lemma}

\begin{proof}
Choose a spanning tree $T$ of $H'$ with a root~$r$, and let
$v_1,\ldots,v_m$ be the vertices of $H'$ in the order in which a
depth-first search of $T$ from $r$ first reaches them. For every
vertex~$v$, the descendants of $v$ in~$T$, including $v$ itself,
occupy consecutive positions in this order. Let $s_1,\ldots,s_\ell$ be
the sequence obtained from $v_1,\ldots,v_m$ by repeating each vertex
as many times as its deficiency, and let $J$ be obtained from $H'$ by
adding the edges $s_is_{i+\ell/2}$ for $1\leq i\leq \ell/2$. Every
vertex occurs at most twice in the sequence, in consecutive positions,
and $\ell/2\geq 2$. So no added edge is a loop, and $J$ is a closure
of~$H'$.

Let $b$ be an edge of~$J$. If $b$ is an added edge, then it lies on a
cycle formed with a path of $H'$ between its ends. If $b$ is an edge
of $H'$ and not a bridge of~$H'$, then it lies on a cycle of~$H'$.
Suppose that $b$ is a bridge of~$H'$. Then $b$ is an edge of~$T$, and
the component $C$ of $H'-b$ that does not contain $r$ consists of the
descendants of one end of~$b$. Hence the terms of the sequence that
are vertices of $C$ occupy a set $I$ of consecutive positions, and by
\Cref{lem:deficient} neither $I$ nor its complement is empty. Place
the positions $1,\ldots,\ell$ in this order around a circle. The added
edges join antipodal positions, and $I$ and its complement are two
complementary arcs. One of these arcs has at most $\ell/2$ positions.
Such an arc contains no two antipodal positions, so each of its
positions is joined by an added edge to a position on the other arc.
Thus some added edge joins $C$ to the other component of~$H'-b$, and
$b$ lies on a cycle of~$J$.
\end{proof}

A \emph{digon} of a cubic graph is a pair of vertices joined by two
parallel edges. A closure of $H'$ is connected and has more than two
vertices, so it has no three parallel edges.

\begin{lemma}\label{lem:digons}
The graph $H'$ has a bridgeless closure in which every digon
contains~$z$.
\end{lemma}

\begin{proof}
Among the bridgeless closures of~$H'$, which exist by
\Cref{lem:closure}, let $J$ be one with the smallest number of digons.
Suppose that $J$ has a digon $\{a,b\}$ with $z\notin\{a,b\}$. Since
$H'$ is simple, one of the two edges joining $a$ and $b$ is an added
edge; call it $e$, and call the other one~$f$.

We claim that some added edge $g$ joins $z$ to a vertex
$d\notin\{a,b\}$. Of the two added edges at $z$, at most one can
meet $\{a,b\}$. Indeed, if $f$ is an added edge, then $e$ and $f$
exhaust the deficiencies of both $a$ and~$b$, so neither added edge
at $z$ meets $\{a,b\}$. If $f$ belongs to $H'$, then each of $a$
and $b$ is incident with $e$, with $f$ and with one further edge.
If both further edges were added
edges, then $a$ and $b$ would be leaves of~$H'$ and would form a
component of~$H'$, which is connected and has more than two vertices.
This proves the claim.

Let $R=J-e-g$. The graph $J-g$ is connected, because $g$ is not a
bridge of~$J$, and $e$ is parallel to~$f$; hence $R$ is connected. In
$R$ the vertex $a$ has exactly two neighbours, $b$ and a vertex~$a'$,
and $b$ has exactly two neighbours, $a$ and a vertex~$b'$. We have
$a'\neq b'$, for otherwise only one edge of $J$ would leave
$\{a,b,a'\}$, and it would be a bridge of~$J$. Let
\[
  J_1=R+az+bd \qquad\text{and}\qquad J_2=R+ad+bz .
\]
Both are closures of~$H'$. A bridge $\beta$ of $R$ \emph{separates}
two vertices if they lie in different components of~$R-\beta$. Since
$J$ has no bridge, every bridge of $R$ separates $a$ from~$b$ or $z$
from~$d$, and the only bridge of $R$ that can separate $a$ from $b$
is~$f$.

Suppose first that $f$ is a bridge of $R$ that separates $z$
from~$d$. Let $A$ and $B$ be the components of $R-f$ that contain $a$
and~$b$, and let $J^*$ be the one of $J_1,J_2$ in which both new edges
join $A$ to~$B$. Then $f$ lies on a cycle of~$J^*$. Every other bridge
$\beta$ of $R$ separates $z$ from $d$ and has $a$ and $b$ on the same
side, so exactly one new edge joins the two components of~$R-\beta$.
The new edges lie on cycles of $J^*$ because $R$ is connected. Hence
$J^*$ is bridgeless. Neither new edge is parallel to an edge of~$R$,
because $f$ is the only edge of $R$ between $A$ and~$B$.

Suppose now that $f$ is not such a bridge. Then every bridge $\beta$
of $R$ separates exactly one of the pairs $\{a,b\}$ and $\{z,d\}$. If
$\beta$ separates $a$ from~$b$, then $z$ and $d$ lie in the same
component of $R-\beta$ together with exactly one of $a$ and~$b$, and
in each of $J_1,J_2$ the new edge at the other one joins the two
components. If $\beta$ separates $z$ from~$d$, then $a$ and $b$ lie in
the same component together with exactly one of $z$ and~$d$, and again
a new edge of each of $J_1,J_2$ joins the two components. As $R$ is
connected, the new edges lie on cycles. Hence $J_1$ and $J_2$ are both
bridgeless. A new edge at $a$ is parallel to an
edge of $R$ only if its other end is~$a'$, and a new edge at $b$ only
if its other end is~$b'$. Since $a'\neq b'$ and $z\neq d$, the
conditions $z=a'$ or $d=b'$, under which $J_1$ has such an edge, and
the conditions $d=a'$ or $z=b'$, under which $J_2$ has one, cannot
hold simultaneously. Let $J^*$ be one of $J_1,J_2$ in which no new
edge is parallel to an edge of~$R$.

In both cases $J^*$ is a bridgeless closure of~$H'$ whose two new
edges have no common end and are parallel to no edge of~$R$. So every
digon of $J^*$ is a digon of~$R$, hence a digon of $J$ other than
$\{a,b\}$. This contradicts the choice of~$J$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:completion}]
Let $J$ be a bridgeless closure of $H'$ in which every digon
contains~$z$ (\Cref{lem:digons}). The edges of $J$ at $z$ are the edge
$zy$ of $H$ and two added edges $g_1=zw_1$ and $g_2=zw_2$, where
$w_1=w_2$ is possible. Let $J^+$ be the graph obtained from the
disjoint union of $J-g_1-g_2$ and $P-\{p,q\}$ by adding the four edges
$zq_1$, $zq_2$, $w_1p_1$ and~$w_2p_2$; see
Figure~\hyperlink{gp:fig:F}{1}(b). It is a cubic graph with
$|V(H')|+8$ vertices.

The graph $J^+$ is simple. Indeed, a digon of $J$ contains $z$ and so
involves $g_1$ or~$g_2$; hence $J-g_1-g_2$ is simple. The four new
edges have distinct ends in $P-\{p,q\}$, which is simple.

The graph $J^+$ is $2$-connected. Let $D$ be the subgraph of $J^+$
induced by $z$ and the vertices of $P-\{p,q\}$; it is a copy of $P-p$
in which $z$ takes the place of~$q$. Since $P$ is $3$-connected, $D$
is $2$-connected, and every edge of $D$ lies on a cycle of~$D$. Every
other edge of $J^+$ corresponds to an edge of~$J$, where $w_ip_i$
corresponds to~$g_i$, and so lies on a cycle $C$ of~$J$. If $C$ avoids
$z$, it is a cycle of~$J^+$. Otherwise $C$ contains two of the edges
$zy$, $g_1$, $g_2$, and replacing $z$ by a path of $D$ between the
corresponding two of the vertices $z$, $p_1$, $p_2$ turns $C$ into a
cycle of~$J^+$. Thus $J^+$ is bridgeless. It is connected, because $J$ and $D$ are
connected, and hence $2$-connected.

The graph $J^+$ is a snark. The vertices of $P-\{p,q\}$ induce in
$J^+$ the $4$-pole~$F$, whose dangling edges at $q$ come from the
edges $zq_1$ and~$zq_2$. By \Cref{lem:F} a colouring of $J^+$ would
give these two edges the same colour, although they have the common
end~$z$.

Finally let $M'$ be the multipole whose vertices are the vertices of
$J^+$ outside~$X$ and whose edges are the edges of $J^+$ that are not
edges of~$H$, where every end of such an edge at a vertex of $X$
becomes a free end. Then $M'$ is a $k$-pole. At each $v\in X$ match
the $3-\deg_H(v)$ dangling edges of $M_X$ at $v$ with the ends freed
at~$v$. This gives $J^+=M_X*M'$. The vertices of $M'$ are the eight
vertices of $P-\{p,q\}$ and, if $k$ is odd, the vertex~$t$. The edges
of $M'$ are the edges of $P-\{p,q\}$, the four edges $zq_1$, $zq_2$,
$w_1p_1$ and $w_2p_2$, the edges at $t$ if $k$ is odd, and isolated
edges. A colouring of~$F$, which exists by \Cref{lem:F}, colours the
edges of the first two kinds. At most one of them is incident
with~$t$, because $t$ is incident with only one added edge of~$J$. So
the colouring extends to~$M'$: the remaining edges at $t$ receive the
colours missing at~$t$, and the isolated edges are coloured
arbitrarily.
\end{proof}

\section{An edge cut with a leaf on each side}\label{sec:cut}

\begin{proposition}\label{prop:cut}
Let $G$ be a $2$-connected irreducible snark with at least $20$
vertices. Then $V(G)$ has a partition $\{X,Y\}$ such that $|X|\geq
10$, $|Y|\geq 10$, and each of the graphs $G[X]$ and $G[Y]$ is
connected, contains a cycle and has a leaf.
\end{proposition}

Throughout this section $G$ is a $2$-connected irreducible snark with
$2s$ vertices, where $s\geq 10$. By \Cref{lem:bicritical} the graph
$G$ is simple, has girth at least five, and satisfies
$|\delta(S)|\geq 4$ for every set $S$ of vertices with $2\leq|S|\leq
2s-2$. A partition $\{X,Y\}$ of $V(G)$ is \emph{suitable} if it has
the properties required in \Cref{prop:cut}, and \emph{balanced} if
$|X|=|Y|=s$ and both $G[X]$ and $G[Y]$ are connected. In a balanced
partition with $k=|\delta(X)|$ each of $G[X]$ and $G[Y]$ has
$(3s-k)/2$ edges; we call this number the \emph{size} of the
partition. It is at least $s-1$. For $x\in X$ and $y\in Y$, to
\emph{exchange} $x$ and $y$ is to pass to the partition
$\{(X\setminus\{x\})\cup\{y\},\,(Y\setminus\{y\})\cup\{x\}\}$.

\begin{lemma}\label{lem:balanced}
The graph $G$ has a balanced partition.
\end{lemma}

\begin{proof}
Since $G$ is $2$-connected, its vertices can be ordered
$v_1,\ldots,v_{2s}$ in such a way that every $v_i$ with $1<i<2s$ has
a neighbour $v_j$ with $j<i$ and a neighbour $v_j$ with $j>i$; this is
the $st$-numbering of Lempel, Even and Cederbaum~\citep{LEC67}
for an edge $v_1v_{2s}$. Let $X=\{v_1,\ldots,v_s\}$ and
$Y=\{v_{s+1},\ldots,v_{2s}\}$. From every vertex of $X$ a path with
decreasing indices leads to~$v_1$, and from every vertex of $Y$ a path
with increasing indices leads to~$v_{2s}$. So $G[X]$ and $G[Y]$ are
connected.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:trees}
If $G$ has a balanced partition of size $s-1$, then it has a balanced
partition of size~$s$.
\end{lemma}

\begin{proof}
Let $\{X,Y\}$ be a balanced partition of size~$s-1$. Then $G[X]$ and
$G[Y]$ are trees, and each has at least two leaves. Let $x_1,x_2$ be
leaves of $G[X]$ and $y_1,y_2$ leaves of~$G[Y]$. Since $G$ has no
cycle of length four, some $x\in\{x_1,x_2\}$ is not adjacent to some
$y\in\{y_1,y_2\}$. Exchange $x$ and~$y$. The graph $G[X\setminus\{x\}]$
is a tree with $s-1$ vertices, and $y$ has exactly two neighbours
in~$X$, both different from~$x$. So the new part that contains $y$
induces a connected graph with $s$ vertices and $s$ edges. The same
holds for the other part.
\end{proof}

\begin{lemma}\label{lem:unicyclic}
If $G$ has a balanced partition of size~$s$, then it has a suitable
partition or a balanced partition of size~$s+1$.
\end{lemma}

\begin{proof}
Let $\{X,Y\}$ be a balanced partition of size~$s$. Each of $G[X]$ and
$G[Y]$ is connected and has $s$ vertices and $s$ edges, so it contains
a cycle, and it is a cycle if it has no leaf. If both graphs have
leaves, the partition is suitable.

Suppose that $G[Y]$ is a cycle and $G[X]$ has a leaf~$x$. Let
$y_1,y_2$ be the two neighbours of $x$ in~$Y$. Since $s\geq 10$, the
cycle $G[Y]$ has a vertex $y$ that is different from $y_1$ and $y_2$
and adjacent to neither of them. Exchange $x$ and~$y$. The graph
$G[Y\setminus\{y\}]$ is a path whose two ends are the neighbours
of $y$ on the cycle, and $x$ is adjacent to the two inner
vertices $y_1,y_2$ of this path and to none of its other vertices. So
the new part that contains $x$ induces a connected graph that contains
a cycle and has two leaves. The graph $G[X\setminus\{x\}]$ is
connected and has $s-1$ vertices and $s-1$ edges, so it contains a
cycle. The vertex $y$ has exactly one neighbour in~$X$, and this
neighbour is not~$x$. So $y$ is a leaf of the graph induced by the new
part that contains it, and the new partition is suitable. The case in
which $G[X]$ is a cycle and $G[Y]$ has a leaf is symmetric.

Suppose finally that $G[X]$ and $G[Y]$ are both cycles. Then the edges
of $\delta(X)$ form a perfect matching of~$G$; for a vertex $v$ let
$v^*$ be the vertex matched to it. Let $x_1x_2x_3$ be a path in the
cycle~$G[X]$. The cycle $G[Y]$ has $s\geq 10$ paths with three
vertices, and at most nine of them contain one of $x_1^*,x_2^*,x_3^*$.
Let $y_1y_2y_3$ be a path in $G[Y]$ that contains none of these three
vertices, and let
\begin{align*}
  X'&=(X\setminus\{x_1,x_2,x_3\})\cup\{y_1,y_2,y_3\},\\
  Y'&=(Y\setminus\{y_1,y_2,y_3\})\cup\{x_1,x_2,x_3\}.
\end{align*}
The graph $G[X']$ consists of the path $G[X\setminus\{x_1,x_2,x_3\}]$
with $s-3$ vertices, the path $y_1y_2y_3$, and the three edges
$y_iy_i^*$, whose ends $y_i^*$ lie in $X\setminus\{x_1,x_2,x_3\}$. It
is connected and has $(s-4)+2+3=s+1$ edges. By symmetry the same holds
for~$G[Y']$, so $\{X',Y'\}$ is a balanced partition of size~$s+1$.
\end{proof}

Let $\{X,Y\}$ be a balanced partition. A vertex $v$ of $X$ is
\emph{movable} in $X$ if it has exactly two neighbours in $X$ and
$G[X\setminus\{v\}]$ is connected; movable vertices of $Y$ are defined
in the same way. We recall that removing the bridges of a connected
graph leaves components without bridges, and that contracting each of
these components to a single vertex produces a tree whose edges are
the bridges. A component with more than one vertex has minimum degree
at least two, and, if the graph has maximum degree at most three, no
cut vertex.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:movable}
Let $\{X,Y\}$ be a balanced partition. If $G[X]$ has no leaf, then at
least three vertices are movable in~$X$.
\end{lemma}

\begin{proof}
Every vertex of $X$ has two or three neighbours in~$X$, and a vertex
with two neighbours in $X$ is incident with exactly one edge
of~$\delta(X)$.

If $G[X]$ has no bridge, then it has no cut vertex, and every vertex
with two neighbours in $X$ is movable. There are $|\delta(X)|\geq 4$
such vertices.

Suppose that $G[X]$ has bridges. Let $C$ be a component of the graph
obtained from $G[X]$ by removing its bridges such that exactly one
bridge~$b$ is incident with~$C$, and let $c$ be the end of $b$
in~$C$. Since $G[X]$ has no leaf, $C$ has more than one vertex, so
every vertex of $C$ has at least two neighbours in~$C$, and $C-v$ is
connected for every vertex~$v$ of~$C$. As $|\delta(V(C))|\geq 4$, at
least three edges other than $b$ leave~$C$, and they belong
to~$\delta(X)$. Choose three of these edges. Their ends in $C$ are
distinct vertices other than~$c$, each with exactly two neighbours
in~$X$. Let $v$ be one of
them. The graph $G[X\setminus\{v\}]$ consists of $C-v$ and of the
component of $G[X]-b$ that does not contain~$C$, joined by $b$ at the
vertex $c\neq v$. So it is connected, and $v$ is movable.
\end{proof}

\begin{lemma}\label{lem:rich}
If $G$ has a balanced partition of size at least $s+1$, then it has a
suitable partition.
\end{lemma}

\begin{proof}
Let $\{X,Y\}$ be a balanced partition of size $m\geq s+1$. Both
$G[X]$ and $G[Y]$ contain cycles. If both have leaves, the partition
is suitable. So we may assume that $G[X]$ has no leaf.

Suppose that some vertex $y$ is movable in~$Y$. It has exactly one
neighbour in~$X$, so by \Cref{lem:movable} there is a vertex $x$ that
is movable in $X$ and not adjacent to~$y$. Exchange $x$ and~$y$. The
graph $G[X\setminus\{x\}]$ is connected and has $s-1$ vertices and
$m-2\geq s-1$ edges, so it contains a cycle. The only neighbour of $y$
in $X$ lies in $X\setminus\{x\}$. Hence the new part that contains $y$
induces a connected graph with a cycle in which $y$ is a leaf. By
symmetry the same holds for the other part, with the leaf~$x$. The new
partition is suitable.

Suppose from now on that no vertex is movable in~$Y$. Let
$\mathcal{T}$ be the tree obtained from $G[Y]$ by contracting each
component of the graph $G[Y]$ minus its bridges to a single vertex. We
call a component with more than one vertex a \emph{cyclic component}.
Every cycle of $G[Y]$ lies in a cyclic component, so there is at least
one. Let $\mathcal{T}_0$ be the smallest subtree of $\mathcal{T}$ that
contains all cyclic components, and let $K$ be a cyclic component
that is a leaf of~$\mathcal{T}_0$, or the only vertex of
$\mathcal{T}_0$ if there is only one cyclic component. At most one
bridge at $K$ belongs to~$\mathcal{T}_0$. For every other bridge $b$
at~$K$, the component of $G[Y]-b$ that does not contain $K$ contains
no cycle; we call it a \emph{pendant tree} at~$K$.

Every vertex $v$ of $K$ has three neighbours in~$Y$. Indeed, $v$ has
at least two neighbours in~$K$. If it had no further neighbour in~$Y$,
then, since $K-v$ is connected and every bridge at $K$ is incident
with a vertex other than~$v$, the graph $G[Y\setminus\{v\}]$ would be
connected and $v$ would be movable in~$Y$. Consequently no edge joins
$K$ to~$X$, and every edge of $\delta(V(K))$ is a bridge of~$G[Y]$.
Let $d=|\delta(V(K))|$; then $d\geq 4$. Distinct bridges at $K$ are
incident with distinct vertices of~$K$. At least $d-1\geq 3$ of them
lead to pendant trees. Let $T$ be a pendant tree, joined to $K$ by the
bridge $uv$ with $u\in V(T)$ and $v\in V(K)$, and let
\[
  X'=X\cup V(T)\cup\{v\},\qquad Y'=Y\setminus X'.
\]
We show that $\{X',Y'\}$ is suitable.

Every pendant tree contains a leaf of~$G[Y]$: if it has only one
vertex, this vertex is a leaf of~$G[Y]$, and otherwise it has a leaf
that is not incident with the bridge joining it to~$K$. A leaf of
$G[Y]$ has two neighbours in~$X$. Hence $G[X\cup V(T)]$ is connected.
The vertex $v$ is adjacent to $u$ and its other two neighbours lie
in~$K$, so $G[X']$ is connected and $v$ is a leaf of it. Moreover
$G[X']$ contains a cycle of $G[X]$, and $|X'|>s\geq 10$.

The graph $G[Y']$ is obtained from $G[Y]$ by removing $T$ and~$v$.
It is connected, because $K-v$ is connected and $uv$ is the only
bridge at~$v$. It has a leaf, because a pendant tree other than $T$
contains a leaf of~$G[Y]$, whose only neighbour in $Y$ lies in~$Y'$.
The removal of $T$ and $v$ deletes $|V(T)|+1$ vertices and
$|V(T)|+2$ edges, namely the edges of~$T$, the bridge $uv$ and the two
edges joining $v$ to~$K$. So $G[Y']$ has $s-|V(T)|-1$ vertices and
$m-|V(T)|-2\geq s-|V(T)|-1$ edges, and it contains a cycle.

It remains to show that $|Y'|\geq 10$. Recall that every cycle has at
least five vertices. If there is a cyclic component $K_2\neq K$, then
$Y'$ contains the at least four vertices of $K-v$, the at least five
vertices of~$K_2$, and at least one vertex in each of two pendant
trees at~$K$, so $|Y'|\geq 11$. Suppose that $K$ is the only cyclic
component. Then all $d$ bridges at $K$ lead to pendant trees, and $K$
has $m-s+1\geq 2$ more edges than a spanning tree of~$K$. Let $h$ be
the number of vertices of~$K$. We claim that $h\geq 7$. A shortest
cycle $C$ of $K$ is an induced cycle and is not all of~$K$, so $K$
has a vertex outside~$C$. If $h\leq 6$, then $C$ has five vertices and
$K$ has exactly one vertex outside~$C$; its two or three neighbours
lie on~$C$, and two of them together with a path of $C$ of length at
most two form a cycle of length at most four, which is impossible.
Next, every vertex of $K$ has degree three in $G[Y]$ and exactly $d$
edges leave~$K$, so $3h-d$ is even. As $h\geq 7$ and $d\geq 4$, this
gives $h+d\geq 12$. The set $Y'$ contains the $h-1$ vertices of $K-v$
and at least one vertex in each of $d-1$ pendant trees, so
$|Y'|\geq h+d-2\geq 10$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:cut}]
By \Cref{lem:balanced} the graph $G$ has a balanced partition, of
size at least~$s-1$. By \Cref{lem:trees,lem:unicyclic} it has a
suitable partition or a balanced partition of size at least $s+1$,
and in the latter case it has a suitable partition by \Cref{lem:rich}.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}

Let $G_1$ and $G_2$ be simple cubic graphs, let $a_1b_1$ and $a_2b_2$ be two
edges of $G_1$ with no common end, and let $x$ and $y$ be adjacent
vertices of~$G_2$, where $x$ has the further neighbours $x_1,x_2$ and
$y$ has the further neighbours $y_1,y_2$. The \emph{dot product}
$G_1\cdot G_2$ is obtained from the disjoint union of
$G_1-\{a_1b_1,a_2b_2\}$ and $G_2-\{x,y\}$ by adding the edges
$a_1x_1$, $b_1x_2$, $a_2y_1$ and $b_2y_2$ \citep{I75}. The result
depends on the choice of the edges and vertices.

\begin{proof}[Proof of \Cref{thm:main}]
The snark $G$ is bicritical. Suppose first that $G$ has at least $20$
vertices, and let $\{X,Y\}$ be a partition of $V(G)$ as in
\Cref{prop:cut}. By \Cref{lem:bicritical}\ref{it:colourable} the
multipoles $M_X$ and $M_Y$ are colourable. By \Cref{prop:completion},
applied to $X$ and to~$Y$, there are colourable multipoles $M'$ and
$N'$ with at most nine vertices each such that $M_X*M'$ and $M_Y*N'$
are simple $2$-connected snarks. They form a decomposition of $G$
at~$\delta(X)$. It is proper, because $|X|+9<|X|+|Y|$ and
$|Y|+9<|X|+|Y|$.

Suppose now that $G$ has fewer than $20$ vertices. The irreducible
snarks with fewer than $20$ vertices are $\Db$, the Petersen graph and
the two Blanu\v{s}a snarks, which have $18$ vertices
\citep[p.~276]{NS96}. This agrees with \citep[Table~1]{BGHM13}:
among the cyclically $4$-edge-connected snarks of
girth at least five, to which $G$ belongs by
\citep[Proposition~4.8]{NS96}, one has ten vertices, none has $12$,
$14$ or $16$, and two have~$18$. Hence $G$ is a Blanu\v{s}a snark.
Both Blanu\v{s}a snarks are dot products of two copies of the Petersen
graph \citep[Section~2]{Gh08}. So we
may assume that $G=G_1\cdot G_2$ with $G_1=G_2=P$, in the notation
introduced before this proof. Let
$X=V(G_2)\setminus\{x,y\}$ and $Y=V(G_1)$. Then $|\delta(X)|=4$, the
graph $G[X]=G_2-\{x,y\}$ has eight vertices, and
$G[Y]=G_1-\{a_1b_1,a_2b_2\}$ has ten. Both are connected, because $P$
is $3$-connected, and both contain cycles, because they have more
edges than a tree. By \Cref{lem:bicritical}\ref{it:colourable} the
multipoles $M_X$ and $M_Y$ are colourable. Let $M'$ be the $4$-pole
that consists of two adjacent vertices, each incident with two
dangling edges, and let $N'$ consist of two isolated edges. Both are
colourable. With suitable bijections of the free ends, $M_X*M'$ is
$G_2$ and $M_Y*N'$ is~$G_1$. Thus $G$ has a proper $4$-decomposition
whose factors are two copies of~$P$, and $P$ is a simple
$2$-connected snark.
\end{proof}

\begin{proof}[Proof of \Cref{cor:primitive}]
The Petersen graph $P$ is irreducible \citep[p.~276]{NS96}, and it is
the smallest $2$-connected snark \citep[p.~259]{NS96}. Let $B$ be a
bridgeless cubic graph with fewer than ten vertices. Each component
of $B$ is $2$-connected or consists of two vertices joined by three
parallel edges, so $B$ is colourable. Hence no bridgeless snark has
fewer vertices than~$P$. So $P$ has no admissible proper
decomposition, and $P$ is primitive. By \Cref{thm:main} every other
$2$-connected irreducible snark has an admissible proper decomposition
and is not primitive.

Let $G$ be an irreducible snark other than~$\Db$. It is connected,
since otherwise an uncolourable component gives a proper $0$-reduction.
Then $G$ is bicritical, and by \citep[Proposition~4.8]{NS96}
no set of fewer than four edges of $G$ separates two subgraphs that
contain cycles. A bridge of a connected cubic graph
separates two subgraphs of minimum degree at least two, and such
subgraphs contain cycles. Hence $G$ is connected and bridgeless. It
has more than two vertices, because the only cubic graph with two
vertices other than~$\Db$ consists of three parallel edges and is
colourable. Therefore $G$ is $2$-connected. The dumbbell graph is
irreducible
\citep[p.~256]{NS96}, so it is the only irreducible snark that is not
$2$-connected. It has no proper decomposition, because a cubic graph
with fewer than two vertices has no vertices and is colourable. Hence
$\Db$ is primitive.
\end{proof}

\section{Decompositions into snarks with bridges}\label{sec:bridges}

Let the vertices of the Petersen graph $P$ be $u_0,\ldots,u_4$ and
$v_0,\ldots,v_4$, with the edges $u_iu_{i+1}$, $u_iv_i$ and
$v_iv_{i+2}$ for $0\leq i\leq 4$, indices being taken modulo~$5$.

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:Q}{}%
\centering
\begin{tikzpicture}[x=8.6mm,y=8.6mm,line cap=round,line join=round,
  vertex/.style={circle,fill=black,inner sep=1.35pt},
  one/.style={draw=matchone,line width=1.5pt},
  two/.style={draw=matchtwo,line width=1.5pt,dash pattern=on 4pt off 2pt},
  cut/.style={draw=black!45,line width=.6pt},
  plain/.style={draw=black,line width=.8pt},
  lab/.style={font=\footnotesize,inner sep=1.5pt}]
\begin{scope}
\foreach \i in {0,1,2,3,4}{
  \coordinate (u\i) at ({2*cos(90+72*\i)},{2*sin(90+72*\i)});
  \coordinate (v\i) at ({cos(90+72*\i)},{sin(90+72*\i)});}
\draw[cut] (u0)--(u4) (u0)--(v0) (u1)--(v1) (u2)--(v2) (u3)--(u4)
  (v3)--(v0) (v3)--(v1);
\draw[one] (u0)--(u1)--(u2)--(u3)--(v3);
\draw[two] (u4)--(v4) (v4)--(v1) (v4)--(v2) (v2)--(v0);
\foreach \i in {0,1,2,3,4}{\node[vertex] at (u\i) {};\node[vertex] at (v\i) {};}
\node[lab,above] at (u0) {$u_0$};
\node[lab,left] at (u1) {$u_1$};
\node[lab,below left] at (u2) {$u_2$};
\node[lab,below right] at (u3) {$u_3$};
\node[lab,right] at (u4) {$u_4$};
\node[lab,right=1pt] at (v0) {$v_0$};
\node[lab,above=1pt] at (v1) {$v_1$};
\node[lab] at ($(v2)+(318:.34)$) {$v_2$};
\node[lab] at ($(v3)+(222:.34)$) {$v_3$};
\node[lab,above=1pt] at (v4) {$v_4$};
\end{scope}
\begin{scope}[xshift=52mm]
\coordinate (a) at (0,.75);
\coordinate (b) at (0,-.75);
\coordinate (c) at (1.2,0);
\coordinate (d) at (2.7,0);
\coordinate (e) at (3.9,.75);
\coordinate (f) at (3.9,-.75);
\draw[plain] (a) to[bend left=22] (b);
\draw[plain] (a) to[bend right=22] (b);
\draw[plain] (a)--(c)--(b);
\draw[plain] (c)--(d);
\draw[plain] (d)--(e) (d)--(f);
\draw[plain] (e) to[bend left=22] (f);
\draw[plain] (e) to[bend right=22] (f);
\foreach \v in {a,b,c,d,e,f}{\node[vertex] at (\v) {};}
\node[lab,above left] at (a) {$a$};
\node[lab,below left] at (b) {$b$};
\node[lab,above=2pt] at (c) {$c$};
\node[lab,above=2pt] at (d) {$d$};
\node[lab,above right] at (e) {$e$};
\node[lab,below right] at (f) {$f$};
\end{scope}
\end{tikzpicture}
\caption{Left: the partition of the Petersen graph used in the proof of \Cref{prop:bridges}; the solid heavy edges are the edges of $P[X]$, the dashed heavy edges those of $P[Y]$, and the seven thin edges form $\delta(X)$. Right: the graph~$Q$.}\label{fig:Q}
\end{figure}
\endgroup
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:Q}{}\fi

\begin{proof}[Proof of \Cref{prop:bridges}]
Let
\[
  X=\{u_0,u_1,u_2,u_3,v_3\}\qquad\text{and}\qquad
  Y=\{u_4,v_0,v_1,v_2,v_4\};
\]
see Figure~\hyperlink{gp:fig:Q}{2}. The graph $P[X]$ is the path
$u_0u_1u_2u_3v_3$, the graph $P[Y]$ is the tree with the edges
$v_4u_4$, $v_4v_1$, $v_4v_2$ and $v_2v_0$, and $|\delta(X)|=7$. The
$7$-poles $M_X$ and $M_Y$ are colourable by
\Cref{lem:bicritical}\ref{it:colourable}, because $P$ is
irreducible. The graph $Q$ has a bridge,
so it is a snark, and it has six vertices.

In $M_X$ the vertices $u_0$ and $v_3$ are incident with two dangling
edges each, and $u_1$, $u_2$, $u_3$ with one each. Let $M'$ consist of
two isolated edges and a vertex $f$ incident with three dangling
edges. In the junction $M_X*M'$ let one isolated edge join $u_0$
to~$u_1$ and the other join $u_0$ to~$u_2$, and let $f$ be joined to
$u_3$ by one edge and to $v_3$ by two. The map
$u_0,u_1,u_2,u_3,v_3,f\mapsto a,b,c,d,e,f$ is an isomorphism from
$M_X*M'$ to~$Q$.

In $M_Y$ the vertices $u_4$, $v_1$ and $v_0$ are incident with two
dangling edges each, $v_2$ with one, and $v_4$ with none. Let $N'$ be
a second copy of~$M'$. In the junction $M_Y*N'$ let both isolated
edges join $u_4$ to~$v_1$, and let $f$ be joined to $v_2$ by one edge
and to $v_0$ by two. The map
$u_4,v_1,v_4,v_2,v_0,f\mapsto a,b,c,d,e,f$ is an isomorphism from
$M_Y*N'$ to~$Q$.

The $7$-pole $M'$ is colourable. So the two junctions are the factors of
a $7$-decomposition of~$P$ at~$\delta(X)$, and the decomposition is
proper because $Q$ has six vertices.
\end{proof}

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup
\end{document}